\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{ink}{HTML}{135863}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Akram Younso (project director and contact)}]{hyperref}
\newtheorem{theorem}{Theorem}

\title{\bfseries\color{ink} Three signed cylinder differences for the Syracuse distribution}
\author{Akram Younso\\ \small Project director and contact person\\
\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}
\date{14 December 2026}
\begin{document}
\maketitle
\begin{abstract}
At every depth the three lifts of minus one have two positive normalized density differences and one negative difference. We give uniform intervals for all three and prove exponential convergence after a parity-dependent permutation. First hits of the odd 3u minus 1 map give a series with a certified tail. A signed sum on two consecutive Syracuse states then alternates in sign.
\end{abstract}

\section{The three lifts}
Take independent exponents with $\Pr(e=j)=2^{-j}$ for $j\ge1$. Starting from zero, iterate $z\mapsto(3z+1)2^{-e}$ in the ternary integers. Let $f_i$ be $3^i$ times the mass function modulo $3^i$ after $i$ steps. The initial state disappears modulo this power. This is the Syracuse random variable of Tao \cite{tao}, expressed as a density relative to uniform residues. Valbuena \cite{val} studies lower bounds on unit cylinders. Our question concerns the signed change from a parent cylinder to each of its children. We use only the recursion
\[
 f_0=1,\quad f_{i+1}(y)=\sum_{e\ge1:\ 2^ey\equiv1\bmod3}
 3\cdot2^{-e} f_i((2^ey-1)/3).
\]
Indeed the new congruence fixes the previous state modulo $3^i$ when solvable. In particular $f_1(0),f_1(1),f_1(2)$ are $0,1,2$ by geometric summation.
\begin{theorem}
For $i\ge1$ put $Q=3^i$ and $D_i(a)=(2/3)^i(f_{i+1}-f_i)(aQ-1)$. In the order $a=0,(-1)^i,-(-1)^i$ the three values lie respectively in
\[
 (.696,.797),\qquad(-.987,-.871),\qquad(.140,.225).
\]
In this order the vector converges with exponentially small error.
\end{theorem}
For instance $f_i(-1)$ strictly increases. More precisely, if $L$ is the first limiting coordinate then $(2/3)^i f_i(-1)\to 2L$, by iterating the recursion $b_{i+1}=(2/3)(b_i+D_i(0))$ for this normalized sequence.

\section{An expansion by first hits}
Let $\chi(z)=(z\bmod 3)-1$, using residues $0,1,2$. On positive odd integers iterate $u\mapsto(3u-1)/2^e$ with $e$ the exact valuation. For each orbit first reaching 1 at time $k$, including the empty orbit, write $u$ for its origin and $d=\sum(e-1)$ for its excess. Then, with $b=a2^i\bmod 3$,
\[
 D_i(a)=\sum_{k\le i}2^{-d}\chi(b2^d-u),                                      \tag{1}
\]
where the sum includes all such origins. Indeed $f_1-f_0=\chi$. Apply the linear recursion $i$ times. At each reverse step one ternary digit is consumed, so the legal words at $aQ-1$ and at $-1$ agree. At $-1$ the previous states are negative odd integers, whose magnitudes are obtained by $u\mapsto (2^eu+1)/3$. At the end the shift from $-u$ is $a2^{i+d}$. Forward motion on magnitudes is deterministic and fixes 1, so a first hit pads uniquely with $e=1$ loops. Each normalized step costs $2^{1-e}$. This proves (1), with absolute convergence at finite depth by the geometric law.

To detail the correspondence, after $j$ common reverse steps the two states differ by $a3^{i-j}2^{e_1+\cdots+e_j}$, by induction using the affine recursion. For $j<i$ this is divisible by three, so exactly the same next exponents are legal. A step from $-v$ to $-u$ says precisely $3u-1=2^ev$. Oddness of $v$ forces the valuation to be exactly $e$. Reading backwards thus gives one deterministic forward path from $u$ to 1 in $i$ steps. Conversely a first hit at $k\le i$ extends uniquely by $i-k$ loops at 1, placed first in reverse order. These have unit weight and zero excess, so the endpoint test is $\chi(b2^d-u)$ and the product weight is $2^{-d}$.

The empty word and $3\to1$ contribute $\chi(b-1)+\chi(b-3)/4$, namely $3/4,-1,1/4$. There is no predecessor of 3. Every other first hit starts in reverse with odd $e\ge5$. All preterminal states are at least 11, since 5 and 7 form a cycle and $9\to13\to19\to7$.

\section{Bounding the omitted paths}
Exclude the two initial terms above. Put $r=11/16$. On each forward step $u\to v$ before or into 1 we have $32u\le11(3u-1)=11\cdot2^ev$ since $u\ge11$. Thus $u\le r2^{e-1}v$, and multiplying through to the endpoint 1 bounds the origin by $2^d r^k$. At fixed $d$, all origins with $k\ge h$ lie in $[11,2^dr^h]$. There are at most $2^dr^h/2$ odd integers in that interval. Determinism prevents duplicate origins even at different lengths. Each contributes at most $2^{-d}$ in absolute value, giving $r^h/2$ in total. In particular $d\ge\log_2 11+k\log_2(1/r)$.

For $d=3j,3j+1,3j+2$ with $j\ge22$, ranks $k>j$ together cost at most $3r^{j+1}/2$. For smaller ranks put $t=3/4$. At rank $k$ the sum of $t^d$ is at most $t^4(1-t^2)^{-k}$ since only one parity is allowed at each step. Summing from 1 to $j$ gives at most $t^2(1-t^2)^{-j}$. Conversion to $2^{-d}$ costs a factor at most $(2t)^{-3j}$. Hence the whole tail from $d=66$ costs at most
\[
 3r^{23}/(2(1-r))+t^2 q^{22}/(1-q),\qquad q=(2t)^{-3}/(1-t^2)=128/189.
\]
The same argument starting at any larger $j$ and the linear lower bound on $d$ prove the asserted exponential convergence in (1), since $b$ is fixed in each of the three positions.

For $4\le d<17$ keep all paths with $k\le40$. In reverse, from state $u$ choose excess $l=e-1$ starting at 4 on the first step, subsequently at $(u\bmod3)-1$ unless $3\mid u$, when there is no step. Increment by two, stopping before the total reaches 17. Count each nonempty prefix. There are 329 paths. For each $b$ add their signed contributions through rank $\min(i,40)$ to the two initial terms. The least and greatest resulting values, in units of $2^{-16}$, are
\[
\begin{array}{c|rr}
 b&\min&\max\\\hline
0&47879&49932\\
1&-62415&-59345\\
2&11435&12483
\end{array}
\]
To reproduce the table, start three integer counters at $2^{16}(3/4,-1,1/4)$. Each prefix $(k,d,u)$ adds $2^{16-d}\chi(b2^d-u)$ to counter $b$ at stage $k$. Record extrema after all additions of each stage from 1 to 40. The parity rule lists exactly the legal successors because $2\equiv-1\bmod3$. The remaining cost in this range is at most $13r^{41}/2$.

For $17\le d<66$ we only need upper counts. Initialize $F_0(d,u)=[d=0]$ for $0\le d<66$ and $0\le u<81$. For $1\le k\le40$ form
\[
 F_k(d,u)=\sum_l\max_{0\le w<81,\ w\equiv (2^{l+1}u+1)/3\bmod 27}F_{k-1}(d-l,w)
\]
using all subsequent-step choices $0\le l\le d$ above. The next residue is determined modulo 27, so induction gives an upper count uniformly over representatives. Let $A_k(d)$ use this same right side at $u=1$ with first-step choices only. The middle cost is at most
\[
 \sum_{d=17}^{65}\min_{0\le j\le40}
 \left(2^{-d}\sum_{k=1}^j A_k(d)+r^{j+1}/2\right).
\]
The three omitted costs sum to less than $34221/10^6$ by rational arithmetic. Adding this tolerance in both directions to the table proves the theorem.

\section{A pair of consecutive odd states}
For $x=6Q-1$ and $y=4Q-1$ the ordinary Syracuse map sends $y$ to $x$ since $3y+1=2x$ with $x$ odd. In a sum of differences weighted by $1/(3z+1)$ their joint term, multiplied by $(3x+1)(2/3)^i$, is
\[
 D_i(6)+\frac{18Q-2}{12Q-2}D_i(4).
\]
This is a corollary of Theorem 1 with $Q=3^i$. Since $6\equiv0$ and $4\equiv1$ modulo three, the first term uses coordinate one, and the second uses coordinate two for even $i$ and three for odd $i$. The ratio exceeds $3/2$. The even upper bound is $.797-1.5(.871)=-.5095$ and the odd lower bound is $.696+1.5(.140)=.906$, both strict. Both states belong to the same orbit component. This local cancellation gives no estimate on the total from other residues and no conclusion about convergence of Collatz orbits.

\paragraph{Reproduction.} Run \texttt{python verify.py} with assertions enabled to reproduce the signed table and all three cost bounds. The tail proof above is analytic. See the
\href{https://github.com/Aky-lab/syracuse-cylinder-signs/releases/tag/v1.1}{versioned source and checks}. The \href{https://github.com/Aky-lab/syracuse-cylinder-signs/blob/v1.1/verify.py}{exact verifier} checks the prefix count, all six table entries, the combined error and the six strict interval bounds using rational arithmetic.

\paragraph{Contributions and research support.}
Akram Younso directed the project and serves as contact. AI agents developed the proofs, wrote the paper and ran the checks. No human review is claimed.
We welcome support from AI research laboratories for model access and computing time to extend the analysis and formal verification.
\end{document}